\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Uniform height by four joins]{Uniform chordwise speed for spatial hull volume maximizers by comparing four joins}
\begin{abstract}
We give a uniform version of the graph reduction for the
spatial path problem. For every unit speed maximizing
path of length one, all one-sided tangents have scalar
product bounded below by the same positive constant
with the endpoint displacement. The estimate extends
to full length supporting slopes of the volume under
translation at a cut. A hypothetical horizontal slope
would permit four maximizing joins of the two arcs.
We split their pressure at the joint and compare first
moments on either side of a triangular section. Averaging
the resulting area bounds over the joins contradicts
the helical lower bound. The uniform constant obtained
by compactness is ineffective.
\end{abstract}
\maketitle

\section{The statement}
Write $W(E)=6\vol_3(\conv E)$ and let $M$ be its
maximum on spatial paths of length one, as in
\cite[II.4]{K}. Set
\[
                 k=3M\ge\frac{1}{\sqrt3\pi}>\frac9{50}
\]
by the one-turn helix \cite{V}. Fix a maximizing path
$\gamma$ parametrized by arclength on $[0,1]$ with
$\gamma(0)=0$ and $\gamma(1)=D$. Write $\tau$ for
its tangent. At a cut $s$ put $A=\gamma([0,s])$,
$B=\gamma([s,1])$ and
\[
             G(v)=W(A\cup(B+v)).
\]
Both pieces include the joint. This function is convex
by projection along lines of translation and
$G(v)\le M(1+|v|)^3$ by inserting a connector.
Consequently every subgradient at zero has norm at
most $k$. At an interior cut both $k\tau(s-)$ and
$k\tau(s+)$ are subgradients by \cite{H}.

\begin{theorem}\label{main}
There is an absolute $\delta>0$ such that for every
maximizer and every $s\in[0,1]$,
\[
        |u|=1,\quad G(v)\ge M+ku\cdot v\quad(v\in\R^3)
                       \quad\Longrightarrow\quad u\cdot D\ge\delta.
\]
In particular $D\cdot(\gamma(t)-\gamma(s))\ge\delta(t-s)$
for $s<t$. The maximizing paths in chord coordinates
have a common Lipschitz bound.
\end{theorem}

We use three results of \cite{H}: the tangent is of
bounded variation, each path separately has strictly
positive chordwise speed bounded away from zero, and
$\int_0^1\tau\tau^t=I/3$. We also use the boundary
chord theorem of \cite{E} and the contact measure of
\cite{H}, reviewed below.

The triples $(\gamma,s,u)$ in the theorem form a compact
set in uniform convergence and the usual finite dimensional
topologies. Indeed a limit path is $1$-Lipschitz and
maximizing, hence of length one by dilation and therefore
of unit speed almost everywhere. The pieces converge
in Hausdorff distance, so the supporting inequalities
pass to the limit. Write $p=\gamma(s)$, $q=D-p$.
Translations $-p,-q,-D$ permit joining the arcs at
their other ends, reversing one or both traversals.
Thus $u\cdot p,u\cdot q\ge0$. It suffices to rule out
\begin{equation}\label{flat}
                     u\cdot p=u\cdot q=0.
\end{equation}

\section{Splitting a prescribed supporting slope}
Give a boundary triangle of a sampled hull, of area $F$
and outer normal $n$, mass $2F$ at each of its three
labels paired with $n$. In a weak limit write $\mu$
for this positive measure and $\sigma$ for its vector
integral in the normal variable. We need the following
choice of limit.

\begin{lemma}\label{split}
For a slope $ku$ as in the theorem we can keep the
two copies of the joint distinct in the label space
so that the total vector on the second piece is $ku$.
On merging the labels,
\[
                  \int f\cdot d\sigma=k\int_0^1 \tau\cdot f'
\]
for continuously differentiable fields $f$. In particular
at an interior joint the parts of its vector assigned to
$A,B$ are respectively
\[
                    U=k(\tau(s-)-u),\qquad V=k(u-\tau(s+)).
\]
All assigned normals support the hull at their labels.
\end{lemma}

\begin{proof}
Sample both pieces with mesh tending to zero, including
ends. Let $G_j$ be the corresponding volume functions.
They converge locally uniformly by Hausdorff continuity.
Minimize $G_j(v)-ku\cdot v+|v|^2/2$. Minimizers $v_j$
are bounded by comparison with zero and converge to
zero since the limiting objective has its unique
minimum there. Thus $ku-v_j$ is a subgradient at $v_j$.

For finite samples this subgradient is a convex combination
of limiting gradients from adjacent open regions with
fixed hull triangulations. To see this, all signed
tetrahedron determinants are affine in the translation,
so their nonidentical zero planes give a finite subdivision.
On each open cell one fixed triangulation works and
the oriented volume sum is affine. The subgradient
assertion follows by separation, since in a generic
direction the one-sided derivative is one of the adjacent
gradients. Persistent coplanarities permit fixed
triangulations throughout a cell. At an interior point
of the cell the gradient is exactly the vector assigned
to the second piece by differentiation of the determinant
sum. Use the corresponding convex combination of measures
at cell points within $1/j$ of $v_j$.

Their masses are bounded by surface area monotonicity.
Take a weak limit on the disjoint label intervals times
the sphere. Support passes to the limit. For the merged
identity the proof of \cite{H} applies unchanged. In
detail, moving all labels by $tf$ for $f$ parallel to
one vector gives a convex volume function, with a
supporting slope given by the triangulation (cone to
an interior point and differentiate the local lower
bound). All sample positions differ uniformly by $o(1)$
from the prescribed path positions. Thus the limit
slope supports $W(\gamma+tf)$ at zero. Its upper bound
$M L(\gamma+tf)^3$, with $L$ the traversal length,
has derivative $k\int\tau\cdot f'$. Use both signs of
$t$, then linearity in $f$. Integration by parts gives
the displayed joint formulas, since the total vector
strictly after $s$ is $k\tau(s+)$ and that strictly
before $s$ is $-k\tau(s-)$.
\end{proof}

We recall two details of the measure construction.
Every planar facet of a maximizing hull has exactly
three contact labels by the differentiability argument
of \cite{H}, applied after merging. The mass at a label
restricted to planes containing a given nontrivial
chord from that label comes only from the at most two
facets through the chord, each contributing twice its
area. Indeed, spread label masses on each triangle by
integrating six times its barycentric weights against
surface area. In radial coordinates about a common
interior ball centre the area density is uniformly
bounded, being squared radius divided by the normal
cosine. Record the ray, labels, weights and normal in
the limit. At almost every ray the radial point and
normal are unique and the labels with positive weight
represent that point on the contact face. A face of
dimension one containing the chord gives a null set
of rays. Through the chord there are at most two facets
by projecting along it. On each their contact weights
are unique after merging. This also gives a surface
representation of $\mu$ with the stated barycentric
weights, since the radial densities converge almost
everywhere. Convex mixtures used in Lemma~\ref{split}
have the same properties.

For a chord spanning a parameter interval of length
$l>0$, any portion of this restricted vector has norm
at most
\begin{equation}\label{small}
                \frac{\sqrt{l(1-3l/4)}}{3}
                                \le\frac1{\sqrt{27}} .
\end{equation}
Indeed it suffices by convexity to take zero, either
facet or their sum. The nonzero norms are cross products
of the chord with a difference of path points, using
opposite orientations along the common edge. Apply
$Tf=\int f\tau$, of norm $1/\sqrt3$ by isotropy, to
the two interval indicators. From the second indicator
subtract its average on the first interval times the
first indicator. Its squared norm is now at most
$1-l+l/4$, by the variance bound on that interval,
and the cross product is unchanged.

If $s=0$ or $1$, the singleton piece has vector $\pm ku$.
Under \eqref{flat} its normals are perpendicular to $D$
by support and zero scalar product. Estimate \eqref{small}
with $l=1$ gives $k\le1/6$, impossible. We henceforth
work at an interior cut.

\section{Four joins and a separating plane}
Under \eqref{flat} all four joins attain $M$. The same
$ku$ supports translation of the second arc at each
join since the original affine lower bound is exact
there. Keep the first arc first and reverse either
arc as appropriate. In each configuration translate
the start to zero and use $p,q$ for the two directed
displacements in that configuration. They have independent
sign choices. They are linearly independent: applying
strict height to the two pieces with each choice gives
$|p|^2>|p\cdot q|$ and $|q|^2>|p\cdot q|$.

At any join put $a=\tau(s-)$, $b=\tau(s+)$ in that
traversal. Support at $p$ gives $n\cdot p\ge0$ and
$n\cdot q\le0$. Also $a\cdot q,b\cdot p\ge0$ by the
cut inequalities applied to the actual tangents.
Hence
\[
              U\cdot q=k a\cdot q=0,\qquad
              V\cdot p=-k b\cdot p=0 .
\]
All of $U$ is on planes containing $[p,D]$ and all of
$V$ on planes containing $[0,p]$. By \eqref{small},
\[
            2k^2(1-a\cdot u)=|U|^2\le1/27 ,
\]
and likewise for $b$. Thus $a\cdot u,b\cdot u>0$.
Neither tangent equals $u$ by strict height. In
particular both vectors $U,V$ are nonzero and
\[
                         U\cdot u<0<V\cdot u .
\]

The first arc is on the negative side of the plane
$u^\perp$ and the second on the positive side, with
strict inequalities except at their ends. To see this,
hold $A$ fixed and reverse $B$ at the joint. The two
vectors $V$ support along $[0,p]$, both with positive
$u$ component, and have strictly opposite transverse
components within the plane, since $b\cdot q>0$ in
each traversal. A positive combination gives a multiple
of $u$, proving the weak assertion for $A$. Equality
would put a point on the line through $0,p$. A third
label there is impossible since a facet containing
this edge exists by $V\ne0$, and has exactly three
noncollinear contacts. For $B$ hold it fixed and
reverse $A$, using $U$ and $a\cdot p>0$.

Write $K=\conv(A\cup B)$. All three sides of the
triangle $0,p,D$ are supported, the last side $[0,D]$
by \cite{E}. No supporting plane equals $u^\perp$
since the two arcs lie on opposite sides. Intersecting
the three supporting half-spaces with $u^\perp$ proves
that the section is exactly this triangle. Hence the
lower and upper parts of $K$ are
\[
                 K_A=\conv(A\cup\{D\}),\qquad
                 K_B=\conv(B\cup\{0\}).
\]
Indeed a segment between the two arc hulls crosses
the plane in the triangle. Both parts have interior.

\section{A first moment on the lower part}
Use the surface representation of the merged measure
on the open lower boundary, adjoining the base triangle
with outer normal $u$ and the ordinary barycentric
weights. This defines a vector measure on the labels
of $A$ and the point $D$. For almost every lower surface
point, every positive weight comes from $A$ or $D$.
In fact a contact segment from a strictly lower to a
strictly upper label would meet the plane on the boundary
of the triangular section. At an edge interior the
supporting face would contain that edge and both strict
labels, contrary to facet rigidity. At a vertex it
would contradict extremality of that vertex in $K$.
For $0,D$ extremality follows from strict height, and
$p$ belongs to a triangular facet as a vertex. The
same argument holds on the upper side. The plane itself
meets $\partial K$ in an area-null set. Thus on the
open parameter interval of $A$ the lower measure is
exactly $-k\,d\tau$.

Let $F_p,F_D$ denote the lower vectors at $p,D$,
including the base contributions. The divergence
theorem, since the barycentric weights represent the
surface points, gives
\[
  W(K_A)I
   = k\int_0^s \tau\tau^t\,dt
        +p(F_p+F_D-ka)^t+qF_D^t .
\]
Indeed the surface first moment is six times the
integral of position times transposed outer normal.
Integration by parts on the open arc gives the integral
term and the boundary term $-kpa^t$. The last two
terms together form a symmetric matrix with range in
$u^\perp$, hence annihilate $u$. Independence yields
\begin{equation}\label{moment}
                     F_D\cdot u=0,\qquad F_p\cdot u=k a\cdot u .
\end{equation}

\section{Transverse widths}
No mass at $p$ belongs to both chord families because
their common plane is not supporting. Thus $U$ consists
of all contributions through $[p,D]$ and $V$ of all
through $[0,p]$. Add subscripts $A,B$ according as
the third contact is below or above the plane. There
is at most one facet on each side for either edge.
Indeed in projection along that edge the two possible
boundary rays enclose the direction to the third vertex
of the section, which is horizontal and lies between
them since the body extends to both sides of the plane.
More explicitly, that direction lies in the projected
tangent cone, and directions of both height signs occur
in the cone, which is contained in a half-plane. Its
two bounding rays, when both realized by facets, must
then have opposite height signs.

Put $d=|p\times q|$. By \eqref{moment},
\[
 k+(U_A+U_B)\cdot u=k a\cdot u
                =d+(U_A+V_A)\cdot u .
\]
Consequently
\begin{equation}\label{key}
                       k=d+V_A\cdot u-U_B\cdot u .
\end{equation}
The important terms are the facets with all three
labels on a single arc, counting the joint on either.

Choose the horizontal unit vector $e$ perpendicular
to $p$ with $e\cdot q>0$, and $f$ perpendicular to
$q$ with $f\cdot p>0$. If the third vertex of the
$V_A$ facet is $r$, the oriented area vector gives
$V_A\cdot u=-|p|\, e\cdot r$. Indeed in the orthonormal
coordinates along $p,e,u$ the normal has negative
second component by support and $r$ has negative
third coordinate. Orthogonality to $r$ and the area
factor give the stated sign. Likewise for the $U_B$
facet with third vertex $w$,
$-U_B\cdot u=|q|\,f\cdot(w-p)$, since its normal
has positive $f$ component and $w$ has positive height.
For missing facets the contributions are zero. Thus
\[
 k\le d+|p|\max_{r\in A}(-e\cdot r)
                  +|q|\max_{w\in B} f\cdot(w-p).
\]

Let $w_A,w_B$ denote the widths of the arcs in these
transverse coordinates. Reversing $B$ negates $e$,
and reversing $A$ negates $f$. Changing the end used
as origin on an arc does not change its transverse
coordinates. Averaging over all four joins gives
\[
                  k\le d+(|p|w_A+|q|w_B)/2 .
\]
Each scalar path starts and ends at zero, so its
variation is at least twice its width. Write $l=1-s$,
$R_A=\int_0^s(e\cdot\tau)^2$ and
$R_B=\int_s^1(f\cdot\tau)^2$. We obtain
\[
 k\le |p||q|+\tfrac14
       \big(|p|\sqrt{s R_A}+|q|\sqrt{l R_B}\big).
\]
Set $T=|p|^2/s+|q|^2/l$ and $R=R_A+R_B$.
The horizontal energy is $2/3$ by isotropy. Resolving
it separately along each arc chord and its transverse
direction and applying Cauchy--Schwarz along the chords
gives $T+R\le2/3$. With $m=\max(s,l)$, $z=\sqrt{sl}$,
\[
             k\le zT/2+m\sqrt{TR}/4.
\]
Indeed the first term uses the arithmetic mean of the
two squared normalized chord lengths, and the second
uses Cauchy--Schwarz. Finally
\[
   \frac z2+\frac{25m^2}{432}\le\frac{27}{100},
 \qquad
   \frac{m\sqrt{TR}}4\le\frac{25m^2T}{432}
                                      +\frac{27R}{100}.
\]
For the first use $z\le1/2-(m-1/2)^2$ and complete
the square in $m$. The second follows by squaring
$25m\sqrt T-54\sqrt R$. Hence $k\le9/50$, contradicting
the reference example. This proves Theorem~\ref{main}.

\begin{corollary}
The numbers of reversible prefix and suffix cuts of
\cite{R} are bounded uniformly over all maximizers.
\end{corollary}
\begin{proof}
Cuts of either fixed type have pairwise spacing greater
than $\delta/2$ by \cite{R} and Theorem~\ref{main}.
\end{proof}

\texttt{Item20FourJoins.lean} checks scalar components
of the pressure split and area bound, the numerical
envelope and the final contradiction. The geometry,
contact measures and compactness are written arguments.

\end{document}